\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=30mm,top=26mm,bottom=27mm,headsep=6mm,footskip=11mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage[small,compact]{titlesec}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{174C62}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Brice Pouly},
 pdftitle={Testing local Fourier uniformity of the Liouville function on sets of positive measure},
 pdfsubject={Testing local Fourier maxima in logarithmic and ordinary averages},
 pdfkeywords={Liouville function, local Fourier uniformity, logarithmic averages, Cesaro averages, spectral measures},
 pdfdisplaydoctitle=true,bookmarksnumbered=true,pdfstartview=FitH}
\titleformat{\section}{\normalfont\large\bfseries}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .3ex}{1.05ex plus .25ex}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection}{.65em}{}
\titlespacing*{\subsection}{0pt}{1.9ex plus .5ex minus .25ex}{.7ex plus .2ex}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Gcal}{\mathcal G}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Zh}{\widehat{\mathbb Z}}
\newcommand{\E}{\mathbb E}
\newcommand{\LL}{\mathcal L}
\newcommand{\M}{\mathcal M}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Ex}{\E_X^{\log}}
\newcommand{\ExC}{\E_X^{\mathrm C}}
\newcommand{\ExY}{\E_X^{\mathrm{dy}}}
\newcommand{\Llog}{\LL_{\log}}
\newcommand{\xavg}{\mathbb E_X}
\newcommand{\bp}{\mathcal B_P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dm}{\dd m}
\newcommand{\Prob}{\mathbb P}
\newcommand{\dpi}{\dd\Prob}
\newcommand{\dmu}{\dd\mu}
\newcommand{\Av}{\operatorname{Av}}
\newcommand{\Acal}{\mathcal A}

\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\Thm}[1]{Theorem~\ref{#1}}
\newcommand{\Lem}[1]{Lemma~\ref{#1}}
\hypersetup{pdfinfo={DOI={10.5281/zenodo.25165480}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\fontsize{16}{19.5}\selectfont\bfseries
  Testing local Fourier uniformity of the\\[2pt]
  Liouville function on sets of positive measure\par}
  \vspace{12pt}
  {\large Brice Pouly\textsuperscript{*}\par}
\end{center}
\begingroup\renewcommand{\thefootnote}{\fnsymbol{footnote}}\footnotetext[1]{Prepared with AI assistance.}\endgroup
\begin{abstract}
For a nonempty compact set \(D\) of frequencies, the average local Fourier
maximum of the Liouville function is at least \(d=m(D\cup(-D))\) times
its full-circle value, with \(m\) normalised Lebesgue measure. One set of
positive measure suffices to test vanishing without character twists.
We take logarithmic or ordinary averages before sending the block length
to infinity. The ordinary comparison requires cancellation of Liouville
only at fixed rational frequencies. An additional ordinary upper bound
\(\sqrt{d/2}\) uses two-point cancellation.

Fix a logarithmic limit and a class \(r\bmod q\). The multiset of spectral atom
masses on an ergodic component has a law depending only on \(q/\gcd(q,r)\).
Its expected total mass is common to all classes. Given these masses,
the expected count above each positive threshold is uniform in frequency.
We bound the probability of a hit in \(D\) and the contribution of
successive pairs of atoms. For each \(0<d<1\), stationary models with
division and mean spectrum \(m\) attain our upper bounds by rank.
\end{abstract}

\section{How much of the circle is needed?}\label{intro}
Write \(\lambda(n)=(-1)^{\Omega(n)}\), where \(\Omega\) counts prime factors with multiplicity,
and \(e(t)=\exp(2\pi it)\). On \(\T=\mathbb R/\Z\) let \(m\) be Haar probability
measure. For \(n\geq0\), \(H\geq1\) integers and a nonempty compact \(D\subseteq\T\), put
\[
 F_{n,H}(\theta)=\frac1H\sum_{j=1}^H\lambda(n+j)e(-j\theta),
 \qquad M_{n,H}(D)=\max_{\theta\in D}|F_{n,H}(\theta)|.
\]
Choose the frequency after seeing the block. For each integer \(X\geq1\)
let \(L_X=\sum_{n=1}^X1/n\) and consider the three averages
\[
 \Ex u=\frac1{L_X}\sum_{n=1}^X\frac{u(n)}n,\qquad
 \ExC u=\frac1X\sum_{n=1}^X u(n),\qquad
 \ExY u=\frac1X\sum_{n=X}^{2X-1} u(n).
\]
Fix one of these averages, denote it by \(\xavg\), and set
\[
 A_H(D)=\limsup_{X\to\infty}\xavg M_{n,H}(D),\qquad
 \LL(D)=\lim_{H\to\infty} A_H(D).
\]
We write \(\Llog,\LL_{\mathrm C},\LL_{\mathrm{dy}}\) when the choice matters.

\begin{thm}\label{main}
For each of the three averages and every nonempty compact \(D\), the limit
defining \(\LL(D)\) exists. With \(E=D\cup(-D)\) and \(d=m(E)\),
\begin{equation}\label{comp}
 d\,\LL(\T)\ \leq\ \LL(D)\ \leq\ \LL(\T).
\end{equation}
In particular, if \(m(D)>0\), then \(\LL(D)=0\) if and only if \(\LL(\T)=0\).
\end{thm}

Whether \(\LL(\T)=0\) remains open. \Thm{atom} counts spectral atoms
in residue classes. For \(d\geq1/2\), the second largest pair alone
controls the excess over the lower bound for each logarithmic law.
Corollary~\ref{remainder} gives the corresponding ranks for smaller \(d\).

\newpage
\lead{A set missed by every rational frequency}
Enumerate the rational points of \(\T\) as \((r_i)_{i\geq1}\). From \([1/8,3/8]\)
delete the open arcs of radii \(2^{-i-5}\) about \(r_i\), and call the remainder \(D\).
The deleted length is at most \(\sum_{i\geq1}2^{-i-4}=1/16\). Thus \(D\) has
empty interior and \(m(D)\geq 3/16\). Since \(D\) and \(-D\) are disjoint,
\eqref{comp} gives \(\LL(D)\geq 3\LL(\T)/8\).
Yet for every rational \(\theta\), all the prime dilates \(p\theta\) miss
both sets. This rules out a uniform lower bound for the proportion of returns
to the test set.

The reflection in \eqref{comp} costs nothing since
\(F_{n,H}(-\theta)=\overline{F_{n,H}(\theta)}\). For any nonempty \(C\subseteq\T\),
the supremum over \(C\) equals the maximum over its closure by continuity.
Thus the comparison applies with \(D=\overline C\), even for a dense null set.
Corollary~\ref{small} gives the bound \(2/\pi\) for each average and
specifies the extra input for the ordinary bound \(\sqrt{d/2}\).

\lead{The untwisted test}
The assertion \(\Llog(\T)=0\) is logarithmic local \(1\)-Fourier uniformity
in its initial-interval formulation \cite[(1.5)]{KLRT24}. It is the linear
phase problem arising from Tao's local nilsequence conjecture
\cite[Conjecture~1.7]{Tao17}. McNamara \cite[Theorems~1.14 and~1.16]{McN21}
treated sets of upper box dimension below one and constructed a test set of
Hausdorff dimension one on which vanishing holds. Huang, Xu and Ye
\cite[Theorem~1.3]{HXY24} treated compact sets of packing dimension below
one for the M{\"o}bius function.

Kanigowski, Lema{\'n}czyk, Richter and Ter{\"a}v{\"a}inen (KLRT)
\cite[Corollary~1.1 and Theorem~1.2]{KLRT24} proved logarithmic vanishing
for every closed null set and the implication to the full circle for sets with
nonempty interior. Their Theorem~4.1 allows a measurable set of positive
measure under the hypothesis of vanishing for \(\lambda\chi\) for every
Dirichlet character \(\chi\). The normalisations agree in the limit since
\(L_X=\log X+O(1)\).

Theorem~\ref{main} gives the implication left open in the remark after
\cite[Theorem~4.1]{KLRT24}. Suppose the untwisted test vanishes on a set
of positive measure. Then \(\LL(\T)=0\). For any fixed \(q\)-periodic
weight \(\chi\), write \(\chi(u)=\sum_{b=0}^{q-1}c_b e(bu/q)\). We have
\[
 \frac1H\sum_{j=1}^H\lambda(n+j)\chi(n+j)e(-j\theta)
 =\sum_{b=0}^{q-1}c_b e(bn/q)F_{n,H}(\theta-b/q).
\]
The right side has modulus at most \(\big(\sum_b|c_b|\big)M_{n,H}(\T)\).
Thus each fixed twist vanishes on the whole circle. The constant may
depend on the period.

\lead{Two ways to handle a moving frequency}
KLRT \cite[\S4.2, (4.8)--(4.10)]{KLRT24} use prime dilations
\(\theta\mapsto p\theta\) and discrepancy estimates for intervals of frequencies.
For a general compact set the prime return weights converge in \(L^2(m)\).
To use this at a maximum chosen from the block, we average over an arc of
length comparable to \(H^{-1}\). The factor \(H\) from normalising the arc is
cancelled by a second moment of size \(H^{-1}\). For ordinary averages we
instead retain the maximising frequencies in a limiting measure and exclude
the rationals using only fixed-frequency estimates. Both proofs are in
\sect{direct}.

The order of limits matters. Pilatte \cite[Theorem~1.2]{Pilatte26} obtains
cancellation for ordinary averages over \(X\leq n<2X\) when
\(H=H(X)\geq\exp((\log X)^{2/5+\varepsilon})\) for fixed \(\varepsilon>0\).
Here \(H\) stays fixed throughout the limit superior in \(X\).

\lead{What is known once the masses are given}
In a fixed logarithmic limit observe the signs in a class \(r\bmod q\)
at steps of \(q\). Each ergodic component has its own spectral measure.
The law of its positive atom masses, with multiplicities, depends on the
class only through \(q/\gcd(q,r)\). Even after conditioning on this list,
the expected number of atoms above a threshold in \(D\) is \(m(D)\)
times their number on the circle. This leaves room for dependence between
their positions. If there are \(N>0\) pairs above the threshold, the
conditional probability of meeting \(D\) lies between \(d\) and
\(\min(1,dN)\). This distinction leads to the bounds in
\sect{threshold} and the equality examples in \sect{allsharp}.

\section{Prime dilations and the comparison}\label{direct}

\subsection{Blocks and changes of scale}\label{blocks}
For \(|u|\leq1\), replacing \(u(n)\) by \(u(n+h)\) at fixed \(h\geq0\)
costs at most \(2h/X\) in either ordinary average and \(O_h(1/L_X)\)
in the logarithmic average, by telescoping the weights on the overlap.
Splitting a block at \(H\) gives
\[
 (H+K)M_{n,H+K}(D)\leq H M_{n,H}(D)+K M_{n+H,K}(D).
\]
Thus \(H A_H(D)\) is subadditive. Fekete's lemma gives
\(\LL(D)=\inf_{H\geq1} A_H(D)\) with convergence along all lengths.

We will use two consequences. First, we can impose any fixed divisibility
condition on \(H\). Second, if nonempty compact sets \(K_i\) decrease to
\(K\), then
\begin{equation}\label{continuity}
 \LL(K_i)\downarrow\LL(K).
\end{equation}
Indeed, for fixed \(h\) the maxima on \(K_i\) decrease to the maximum on
\(K\) by compactness, uniformly in \(n\) since there are only \(2^h\) sign
blocks. Hence \(A_h(K_i)\downarrow A_h(K)\). The infima over \(i\) and
\(h\) commute.

For fixed prime \(p\), \(Y=\lfloor X/p\rfloor\) and \(|u|\leq1\) on the
nonnegative integers, grouping \(n=pa+r\) gives
\begin{equation}\label{group}
 \xavg u(\lfloor n/p\rfloor)=\mathbb E_Y u(a)+o_{X\to\infty}(1).
\end{equation}
Each complete group in an ordinary average has \(p\) terms. In the initial
case compare \([1,X]\) with \([p,p(Y+1))\), in the dyadic case
\([X,2X)\) with \([pY,2pY)\). The endpoints and the normalisation cost
\(O(p/X)\) in both cases. For logarithmic weights,
\(\sum_{r=0}^{p-1}(pa+r)^{-1}=a^{-1}+O(a^{-2})\) for \(a\geq1\).
The initial and final groups cost \(O_p(1)\) before normalisation, and
\(L_Y/L_X\to1\). As \(X\) runs through the integers, \(Y\) takes all
large integer values.

\subsection{Restricting to multiples of a prime}\label{restrict}
We use the change of scale of Matom{\"a}ki, Radziwi{\l}{\l} and Tao
\cite[Proposition~2.5, (29)]{MRT20}, who refer to Elliott
\cite[Lemma~4.7]{Elliott79}, and its application by KLRT
\cite[(4.8)--(4.10)]{KLRT24}. The lengths below give exact orthogonality.
For \(P\geq2\) put
\[
 Q=\prod_{p\leq P}p,\qquad W=\sum_{p\leq P}\frac1p,\qquad
 \bp g(\theta)=\frac1W\sum_{p\leq P}\frac{g(p\theta)}p ,
\]
where \(p\) ranges over primes. For a nonempty compact \(K\) and
\(0\leq g\leq\ind_{K\cup(-K)}\), we claim that whenever \(Q\mid H\),
\begin{equation}\label{transport}
 (\bp g)(\theta)|F_{n,H}(\theta)|
 \leq\frac1W\sum_{p\leq P}\frac{M_{\lfloor n/p\rfloor,H/p}(K)}p+W^{-1/2}
 \quad(n\geq0,\ \theta\in\T).
\end{equation}

Give the functions on \(\{1,\ldots,H\}\) the inner product with uniform probability
weights, linear in the first variable. For fixed \(n\) the functions
\[
 u_p(j)=\frac{p\ind_{p\mid n+j}-1}{\sqrt{p-1}},\qquad p\leq P,
\]
are orthonormal. Each divisibility has frequency \(1/p\), and distinct ones have
joint frequency \(1/(pp')\) by the Chinese remainder theorem. Apply Bessel's
inequality to the unit vector \(v(j)=\lambda(n+j)e(-j\theta)\). Writing
\[
 \Delta_p=\frac pH\sum_{\substack{1\leq j\leq H\\p\mid n+j}}v(j)-F_{n,H}(\theta)
          =\sqrt{p-1}\,\langle v,u_p\rangle ,
\]
we obtain
\begin{equation}\label{bessel}
 \sum_{p\leq P}\frac{|\Delta_p|^2}{p-1}\leq1,\qquad
 \frac1W\sum_{p\leq P}\frac{|\Delta_p|}{p}
 \leq\frac1W\left(\sum_{p\leq P}\frac{p-1}{p^2}\right)^{1/2}\leq W^{-1/2}.
\end{equation}
For \(n=pa+r\), \(0\leq r<p\), the selected indices are \(j=pi-r\),
\(1\leq i\leq H/p\). Since \(\lambda(p(a+i))=-\lambda(a+i)\),
\[
 F_{n,H}(\theta)+\Delta_p=-e(r\theta)F_{a,H/p}(p\theta).
\]
Whenever \(g(p\theta)>0\), the modulus on the right is at most \(M_{a,H/p}(K)\).
Multiply the triangle inequality by \(g(p\theta)/p\), sum and use \eqref{bessel}.
This proves \eqref{transport} for every choice of \(\theta\).

\subsection{An arc about a moving maximum}\label{arcs}
Set \(B_P=\bp\ind_E\), recalling \(E=D\cup(-D)\) and \(d=m(E)\). Then
\begin{equation}\label{mix}
 \|B_P-d\|_{L^2(m)}\longrightarrow 0\qquad(P\to\infty).
\end{equation}
Indeed, \(\bp\) is a contraction on \(L^2(m)\) and fixes constants. On
\(e(k\theta)\), \(k\neq0\), its output has norm
\(W^{-1}(\sum_{p\leq P}p^{-2})^{1/2}\) since the frequencies \(kp\)
are distinct. This tends to zero as \(W\to\infty\). Approximation by
trigonometric polynomials gives \eqref{mix}, even if the boundary of \(E\)
has positive measure.

The example in \sect{intro} rules out a uniform replacement of \(B_P\) by \(d\).
The following estimate makes the replacement after averaging. For an arc \(J\)
write \(\Av_J g=m(J)^{-1}\int_J g\dm\).

\begin{lem}\label{arc}
Fix \(H\) and \(0<\delta<1/2\). For any arcs \(J_n\) of length \(2\delta/H\)
and any \(g\in L^2(m)\),
\begin{equation}\label{arcineq}
 \limsup_{X\to\infty}\Ex\Av_{J_n}|g(\theta)F_{n,H}(\theta)|
 \leq\frac{\|g\|_2}{\sqrt{2\delta}} .
\end{equation}
\end{lem}
\begin{proof}
Tao's logarithmic two-point theorem \cite[Theorem~1.2]{Tao16}, applied to
\(n+j,n+k\) with \(j\ne k\) and \(\omega(X)=X\), gives
\(\Ex\lambda(n+j)\lambda(n+k)\to0\). The lower endpoint \(n=1\) costs at
most \(1/L_X\). Expanding the square yields
\begin{equation}\label{flat}
 \Ex |F_{n,H}(\theta)|^2
 =\frac1H+\frac1{H^2}\sum_{\substack{1\leq j,k\leq H\\j\ne k}}
 e((k-j)\theta)\Ex\lambda(n+j)\lambda(n+k)
 =\frac1H+o_H(1).
\end{equation}
The error tends to zero as \(X\to\infty\), uniformly in \(\theta\), since the
sum is finite at fixed \(H\).
Apply Cauchy--Schwarz to the probability measure that first chooses \(n\)
with logarithmic weights and then chooses \(\theta\) uniformly on \(J_n\).
Extending the nonnegative integral to the circle gives
\[
 \left(\Ex\Av_{J_n}|g F_{n,H}|\right)^2
 \leq \Ex\Av_{J_n}|g F_{n,H}|^2
 \leq\frac{H}{2\delta}\int_{\T}|g(\theta)|^2
                     \Ex |F_{n,H}(\theta)|^2\dm(\theta).
\]
Substitution of \eqref{flat} proves \eqref{arcineq}.
\end{proof}

\begin{proof}[Logarithmic case of \Thm{main}]
Take \(\xavg=\Ex\). For \(0<\delta<1/2\), centre \(J_n\) of length
\(2\delta/H\) at a maximiser on \(\T\). The derivative of \(F_{n,H}\) has
norm at most \(\pi(H+1)\leq2\pi H\), so on \(J_n\) we have
\(|F_{n,H}|\geq M_{n,H}(\T)-2\pi\delta\). A similar arc was used in
\cite[proof of (5.6)]{Pouly26} to estimate a fourth moment. Here the
arc controls the error in replacing \(B_P\) by \(d\).

Average \eqref{transport} with \(K=D\), \(g=\ind_E\) on \(J_n\).
Use \(d|F|\leq B_P|F|+|(B_P-d)F|\) with \(F=F_{n,H}\), then average in
\(n\). Taking the limit superior in \(X\) and applying \eqref{group} and
\Lem{arc} gives, for \(Q\mid H\),
\begin{equation}\label{finite}
 d\big(A_H(\T)-2\pi\delta\big)
 \leq\frac1W\sum_{p\leq P}\frac{A_{H/p}(D)}p
       +W^{-1/2}+\frac{\|B_P-d\|_2}{\sqrt{2\delta}} .
\end{equation}
Let \(H\to\infty\) through multiples of \(Q\), with \(P,\delta\) fixed.
The prime average tends to \(\Llog(D)\). Now send \(P\to\infty\) by
\eqref{mix}, then \(\delta\downarrow0\). This gives the lower bound in
\eqref{comp}. Inclusion gives the upper bound for all three averages.
\end{proof}

\lead{Moving logarithmic windows}
Fix any sequence \(I_i=(U_i,V_i]\), \(1\leq U_i<V_i\), with
\(\log(V_i/U_i)\to\infty\). Use normalised \(1/n\) weights on \(I_i\)
and take \(\limsup_i\). The shift argument still applies, and \eqref{flat}
follows with \(X=V_i\), \(\omega=V_i/U_i\) in Tao's theorem. For fixed
\(p\), grouping first gives the interval \(I_i/p\) up to bounded harmonic
mass. Its symmetric difference with \(I_i\) costs \(O_p(1)\), negligible
against \(\log(V_i/U_i)+O(1)\). Thus \eqref{comp} holds along this same
sequence of windows.

\subsection{The distribution of maximising frequencies}\label{ordinary}
We now prove the ordinary comparison without an ordinary two-point estimate.
The only cancellation we require of \(\lambda\) is
\begin{equation}\label{fixed}
 \LL(\{u\})=0\qquad(u\in\Q/\Z).
\end{equation}
In fact, Matom{\"a}ki, Radziwi{\l}{\l} and Tao \cite[Theorem~1.3]{MRT15} give
\[
 \sup_{u\in\T}\ExC |F_{n,H}(u)|
 \ll \frac{\log\log H}{\log H}+\frac1{(\log X)^{1/700}}+\frac1X
 \qquad(10\leq H\leq X).
\]
Here the supremum is outside the average. For integer \(H\), their integral
over \(x\in[0,X]\) splits into unit intervals. For \(n<x<n+1\) the terms
are exactly \(n+1,\ldots,n+H\), up to a common phase. Replacing the origins
\(0,\ldots,X-1\) by \(1,\ldots,X\) costs \(O(1/X)\). The dyadic average
of a nonnegative function is at most twice its initial average up to \(2X\).
This proves \eqref{fixed} for both choices, in fact for every fixed \(u\).

\begin{proof}[Ordinary cases of \Thm{main}]
Fix either ordinary average. At each origin choose a maximiser
\(\theta_{n,H}\) on \(\T\), breaking ties arbitrarily. Weight it by the
size of the maximum, giving the finite measure
\[
 \nu_{H,X}=\xavg\!\left[M_{n,H}(\T)\,\delta_{\theta_{n,H}}\right].
\]
At fixed \(H\) choose endpoints \(X_i=X_i(H)\to\infty\) realising
\(A_H(\T)\) along which \(\nu_{H,X_i}\) converges weakly to \(\nu_H\).
Next take a weak limit \(\nu\) along a subsequence \(H_j\to\infty\) of
the factorials. Both selections are possible by compactness, since the
masses are at most one. Testing against constants gives
\(\nu_H(\T)=A_H(\T)\) and \(\nu(\T)=\LL(\T)\).

For every open \(U\ne\varnothing\), the selected mass in \(U\) is bounded
by the average maximum on \(\overline U\). Applying the open-set inequality
for weak convergence at each step gives
\[
 \nu_H(U)\leq\liminf_i\nu_{H,X_i}(U)\leq A_H(\overline U),\qquad
 \nu(U)\leq\liminf_j\nu_{H_j}(U)\leq \LL(\overline U).
\]
Shrink \(U\) to a compact \(K\) through open neighbourhoods and use
\eqref{continuity}. Thus \(\nu(K)\leq\LL(K)\) for every nonempty compact
\(K\). In particular \eqref{fixed} gives \(\nu(\Q/\Z)=0\) by countability.

Let \(E_\rho\) be the closed \(\rho\)-neighbourhood of \(E\) for \(\rho>0\).
Take \(g(\theta)=(1-\operatorname{dist}(\theta,E)/\rho)_+\), so that
\(\ind_E\leq g\leq\ind_{E_\rho}\). Fix \(P\). For all sufficiently large
\(j\), \(Q\mid H_j\). With \(H=H_j\) held fixed, apply \eqref{transport}
at \(\theta_{n,H}\) with \(K=E_\rho\). For each \(p\leq P\),
\[
 \limsup_i\E_{X_i} M_{\lfloor n/p\rfloor,H/p}(E_\rho)
 =\limsup_i\E_{\lfloor X_i/p\rfloor} M_{a,H/p}(E_\rho)
 \leq A_{H/p}(E_\rho).
\]
The equality uses \eqref{group}. The inequality uses the upper limit over
\emph{all} endpoints. We make no joint maximisation assumption at the
rescaled endpoints. By continuity of \(\bp g\), first letting \(i\to\infty\)
and then \(j\to\infty\) gives
\[
 \int\bp g\dd\nu_H\leq\frac1W\sum_{p\leq P}\frac{A_{H/p}(E_\rho)}p
 +W^{-1/2},\qquad
 \int\bp g\dd\nu\leq\LL(E_\rho)+W^{-1/2}.
\]
For each irrational \(\theta\), Vinogradov's theorem on the distribution
of \(p\theta\) modulo one (see \cite{Vaughan77} and \cite[\S1]{Champagne24})
gives \(\bp g(\theta)\to\int g\dm\) by partial summation. Indeed, the
centred sums over the first \(k\) primes are \(o(k)\), and \(1/p\)
decreases with divergent sum. The measure \(\nu\) was chosen before \(P\)
and gives full mass to irrational points. Dominated convergence now gives
\[
 d\,\LL(\T)\leq\LL(\T)\int g\dm\leq\LL(E_\rho).
\]
Send \(\rho\downarrow0\) using \eqref{continuity} and \(\LL(E)=\LL(D)\).
\end{proof}

\lead{Scope of the argument}
The same proof works with any real completely multiplicative function
\(w\) bounded by one in modulus satisfying \eqref{fixed} for the chosen
average. In \sect{restrict}, the vector has norm at most one and \(-1\)
becomes \(w(p)\), also of modulus at most one. For \eqref{continuity}, at fixed \(h\) use the
common Lipschitz bound \(\pi(h+1)\) and convergence of decreasing compacts in Hausdorff
distance. The proof also covers logarithmic initial averages. For \(\lambda\),
partial summation of the fixed-frequency bound above gives \eqref{fixed}
in this case.

\lead{Two deductions using KLRT}
One can also deduce the logarithmic lower bound from \eqref{transport}
using \cite[Theorem~2.4]{KLRT24}. For each nonempty closed \(Z\), it gives
\(\Llog(Z)\ll m(Z)^{1/4}\) by partial summation. Indeed, at fixed \(H\)
the logarithmic average is, up to \(O(1/L_X)\), the sum of the initial
averages up to \(k\leq X\) with weights \(1/((k+1)L_X)\). The exceptional
endpoints have logarithmic density zero. Shifting the blocks in KLRT by
one costs at most \(2/H\). With \(g\) as above and \(0<\varepsilon<\int g\dm\), put
\(b=\int g\dm\) and \(Z_P=\{\bp g\leq b-\varepsilon\}\). These sets are
closed and \(m(Z_P)\to0\) by the argument for \eqref{mix}. Apply
\eqref{transport} off \(Z_P\) at a maximiser and use \(M_{n,H}(Z_P)\)
on \(Z_P\), with an empty maximum taken as zero. Letting \(X\) and then
\(H\) tend to infinity as in \eqref{finite} gives
\[
 (b-\varepsilon)\Llog(\T)
 \leq\Llog(E_\rho)+\Llog(Z_P)+W^{-1/2}.
\]
Let \(P\to\infty\), then \(\varepsilon,\rho\downarrow0\). The continuous
cutoff ensures that the exceptional set is closed. An open set of arbitrarily
small measure can be dense.

For the ordinary averages one may use \cite[Lemma~4.2]{KLRT24}. Fix \(\rho,\varepsilon>0\). The set \(E_\rho\) is a finite
union of arcs, since only finitely many complementary gaps of \(E\)
have length greater than \(2\rho\). Choose the discrepancy tolerance
small enough for this union. Outside any fixed open neighbourhood \(U\)
of the finitely many rationals of bounded denominator in that lemma,
the exceptional approximation is impossible for all sufficiently large
prime cutoffs. Indeed, the finitely many distances \(\|\ell\theta\|_{\T}\)
in the lemma are bounded away from zero there. Partial summation gives
\[
 \bp\ind_{E_\rho}(\theta)\geq m(E_\rho)-\varepsilon-o(1)
 \quad\text{uniformly for }\theta\notin U .
\]
Apply \eqref{transport} at a maximiser, charging the maxima in \(U\)
to \(M_{n,H}(\overline U)\). After taking the limits in \(X,H,P\)
as above, the cost is at most \(\LL(\overline U)\). Shrink \(\overline U\)
to the finite set of rationals and use \eqref{continuity},
\eqref{fixed} and subadditivity over finite unions. Letting
\(\varepsilon,\rho\downarrow0\) gives \eqref{comp}. The measure argument
in \sect{ordinary} needs only pointwise equidistribution.

\section{What a local maximum measures}\label{components}
A long block detects the largest spectral atom in the chosen set on its own
ergodic component. Frantzikinakis and Host \cite[Theorem~1.6]{FH18} exclude irrational
eigenvalues for the whole logarithmic Furstenberg system of \(\lambda\).
An eigenfrequency can nevertheless vary from component to component. For the relation
between full-circle vanishing and the Gowers--Host--Kra seminorm of order
two, assuming that of order one vanishes, see
\cite[Theorem~1.15 and footnote~36]{ADKL26}.

\subsection{Localising the largest atom}
Let \(S\) be an invertible measure-preserving transformation on a standard
probability space with ergodic decomposition \(\eta=\int\eta_\omega\dpi(\omega)\).
We write \(\E\) for expectation over the component \(\omega\).
For \(|f|\leq1\) let \(\sigma_\omega\) be the spectral measure determined by
\[
 \int_\T e(h\alpha)\dd\sigma_\omega(\alpha)
     =\int (f\circ S^h)\overline f\dd\eta_\omega,\qquad h\in\Z .
\]
Write \(s_\omega(\alpha)=\sigma_\omega(\{\alpha\})\) and
\(a_D(\omega)=\sup_{\alpha\in D}\sqrt{s_\omega(\alpha)}\).
A positive supremum is attained since only finitely many atoms exceed any
positive threshold. Put \(a_D=0\) when there are no atoms in \(D\).

These quantities are measurable. The Fourier coefficients give a measurable
kernel \(\sigma_\omega\), and shrinking balls give joint measurability of
\(s_\omega(\alpha)\). For any nonnegative measurable \(u\),
\begin{equation}\label{kernel}
 \sum_{\alpha:\,s_\omega(\alpha)>0} u(\omega,\alpha)
 =\int_{\{s_\omega>0\}}\frac{u(\omega,\alpha)}{s_\omega(\alpha)}
      \dd\sigma_\omega(\alpha).
\end{equation}
In particular the event \(a_D>t\), \(t>0\), is detected by counting atoms in
\(D\) of mass greater than \(t^2\).

\begin{lem}\label{read}
For each nonempty compact \(D\subseteq\T\),
\[
 M_H(f,D)(x):=\max_{\theta\in D}
 \left|\frac1H\sum_{j=1}^H f(S^jx)e(-j\theta)\right|
 \longrightarrow a_D(\omega)
\]
almost surely on almost every component and in \(L^1(\eta)\).
\end{lem}
\begin{proof}
For the full circle see \cite[Lemma~5.2]{Pouly26}. The atomless case
also follows from Bourgain's uniform Wiener--Wintner theorem
\cite{Bourgain90}, as recalled in \cite[\S1]{EZK13}.
We give a direct proof on one ergodic component. For fixed \(L\),
average the modulated sum over shifts \(0\leq\ell<L\) of its summation interval.
This changes it by at most \(2L/H\), uniformly in \(\theta\).
Cauchy--Schwarz in \(j\) bounds the square of the shifted average by
\[
 \frac1H\sum_{j=1}^H
 \left|\frac1L\sum_{\ell=0}^{L-1}f(S^{j+\ell}x)e(-\ell\theta)\right|^2.
\]
For fixed \(L\) this is a trigonometric polynomial. By the pointwise ergodic
theorem its finitely many coefficients converge almost surely, hence the convergence
is uniform in \(\theta\). With \(K_L(t)=L^{-1}\sum_{\ell=0}^{L-1}e(\ell t)\),
the limiting polynomial gives
\[
 \limsup_{H\to\infty}M_H(f,D)(x)^2
 \leq\max_{\theta\in D}\int_\T |K_L(\alpha-\theta)|^2\dd\sigma_\omega(\alpha)
 \quad\text{for every }L .
\]
The intersection of the full-measure sets over all integers \(L\) still
has full measure. Along a subsequence of \(L\to\infty\), the maximisers
converge to some \(\theta_*\in D\). The geometric sum formula gives convergence
to zero off \(\{\theta_*\}\). There we use dominated convergence. At
\(\theta_*\) the integrand need only be bounded by one, so the limit superior
is at most \(s_\omega(\theta_*)\leq a_D^2\).

If \(a_D>0\), fix a maximising atom \(\alpha\) on this component. Its mass
is the squared norm of the projection of \(f\) onto the \(e(\alpha)\)-eigenspace.
By ergodicity that space is spanned by a function \(\phi\) of modulus one.
At \(\theta=\alpha\) the modulated sum equals
\(\phi(x)H^{-1}\sum_{j=1}^H(f\overline\phi)(S^jx)\), whose modulus tends to
\(|\langle f,\phi\rangle|=a_D\) almost surely. This proves the lower bound.
The value is measurable by \eqref{kernel}, so no joint choice of
eigenfunctions is needed. Disintegration and bounded convergence finish the proof.
\end{proof}

\subsection{Retaining the order of the arithmetic limits}
Let \(T\) act on \(Y=\{-1,1\}^{\Z}\times\Zh\) by
\(T(x,J)=((x_{i+1})_{i\in\Z},J+1)\). The profinite integer \(J\) records the
starting point modulo every positive integer. Put \(f(x,J)=x_0\).
For a chosen average let \(\M\) be the compact set of weak limit points of
the joint laws of
\[
 \big((\lambda(n+j))_{j\in\Z},n\big)
 \qquad\text{with \(n\) sampled according to \(\xavg\), as \(X\to\infty\).}
\]
Fill nonpositive arguments arbitrarily with signs. Every limit is \(T\)-invariant
by the shift estimate in \sect{blocks}. This description includes the logarithmic
windows of \sect{arcs}. For \(\mu\in\M\) let \(\LL_\mu(D)=\int a_D\dpi\)
for \(S=T\) and the decomposition of \(\mu\). Then
\begin{equation}\label{maxlaw}
 \LL(D)=\max_{\mu\in\M}\LL_\mu(D).
\end{equation}
The maximising law at finite length can vary with that length, as in
\cite[\S11, passage to (11.10)]{Quartic26}.

Indeed, for fixed \(H\) the block maximum is continuous in the signs, so
\(A_H(D)=\max_{\mu\in\M}\int M_H(f,D)\dmu\).
Keeping any one law and using \Lem{read} gives \(\LL(D)\geq\LL_\mu(D)\).
In the other direction choose maximising laws \(\mu_H\) and pass to a subsequence
converging to \(\mu_*\). For \(h\leq H\), cutting into \(h\)-blocks and a remainder
and using stationarity gives
\[
 A_H(D)\leq\int M_h(f,D)\dd\mu_H+h/H.
\]
First let \(H\to\infty\) along the subsequence with \(h\) fixed, then let
\(h\to\infty\). This gives \(\LL(D)\leq\LL_{\mu_*}(D)\).
\subsection{Two upper bounds and their inputs}\label{inputs}
\begin{cor}\label{small}
For each average above, \(\LL(D)\leq2/\pi\), and \(\LL(D)=0\) for
countable compact \(D\). For logarithmic averages we also have
\(\LL(D)\leq\sqrt{d/2}\). For either ordinary average this last bound follows
from the fixed-shift estimate
\begin{equation}\label{ordinaryinput}
 \frac1X\sum_{n=1}^X\lambda(n)\lambda(n+h)\longrightarrow0
 \qquad\text{for each fixed integer }h\geq1 .
\end{equation}
\end{cor}
\begin{proof}
For each fixed frequency \(\alpha\), \(\LL(\{\alpha\})=0\) by the
fixed-frequency estimate of \sect{ordinary} or by \eqref{flat} for
logarithmic windows. Thus \eqref{maxlaw} gives \(s_\omega(\alpha)=0\)
almost surely for each limiting law. Taking a countable union proves the
countable case and excludes all rational atoms simultaneously.

If \(\alpha\) is an irrational atom, the corresponding unit eigenfunction
\(\phi\) has Haar distribution on the unit circle, by invariance under the
irrational rotation. Choose its phase to make the coefficient real and
positive. Since \(f\) is a real sign,
\[
 \sqrt{s_\omega(\alpha)}=\int f\operatorname{Re}\phi\dd\mu_\omega
 \leq\int_0^1|\cos(2\pi x)|\dd x=2/\pi .
\]
This gives the first bound by \eqref{maxlaw}.

For the measure-dependent bound, the mean spectrum \(\E\sigma_\omega\)
is \(m\). Its nonzero Fourier coefficients vanish by Tao's theorem
\cite[Theorem~1.2]{Tao16} for logarithmic averages and by
\eqref{ordinaryinput} for ordinary averages. On a dyadic interval subtract
two initial sums. By reality the atoms occur in distinct pairs
\(\pm\alpha\) of equal mass almost surely. Thus
\[
 2\LL_\mu(D)^2\leq 2\E a_D^2\leq\E\sigma_\omega(E)=d.
\]
Use \eqref{maxlaw} once more.
\end{proof}

For the initial logarithmic average, the bound
\(\sqrt{d/2}\leq\sqrt{m(D)}\) improves the dependence on small
\(m(D)\) in the estimate \(\Llog(D)\ll m(D)^{1/4}\) deduced above
from \cite[Theorem~2.4]{KLRT24}. For either ordinary average we use
\eqref{ordinaryinput} for this square-root bound. It follows from
\cite[Theorem~1.1, p.~3]{OpenAI26} with \((a_1,b_1)=(1,0)\) and
\((a_2,b_2)=(1,h)\), \(h>0\) fixed. The positive-measure comparison,
the bound \(2/\pi\) and vanishing on countable compact sets are
independent of this input.

Combining the measure-dependent bound with \eqref{comp}
gives, for any nonempty set \(C\) with the supremum convention,
\[
 \LL(C)=0\quad\Longleftrightarrow\quad
 m(\overline C)=0\ \ \text{or}\ \ \LL(\T)=0 .
\]
For ordinary averages we use \eqref{ordinaryinput} here only to deduce
vanishing from null closure in general. A dense countable set tests the
full maximum. A countable compact set always gives zero.

\section{The frequencies of atoms above a threshold}\label{threshold}
In \sect{ordinary} we did not need the endpoints \(X_i\) and
\(\lfloor X_i/p\rfloor\) to give the same limiting law. A logarithmic window
loses only \(O_p(1)\) of unnormalised mass upon rescaling. This lets us
divide within one fixed law.

Fix \(\mu=\int\mu_\omega\dpi(\omega)\) as above for a logarithmic average.
For \(q\geq1\) and \(0\leq r<q\), put
\[
 C_{q,r}=\{J\equiv r\bmod q\},\qquad
 \eta=\mu_{q,r}=q\ind_{C_{q,r}}\mu,\qquad S=T^q .
\]
On each ergodic component the residues of \(J\) are uniform, since \(T\)
cycles them. The laws \(\eta_\omega=q\ind_{C_{q,r}}\mu_\omega\) are ergodic
for \(S\). Indeed, the \(q\) disjoint translates of an \(S\)-invariant subset of
\(C_{q,r}\) have \(T\)-invariant union. Thus \(\eta=\int\eta_\omega\dpi\)
gives its ergodic decomposition. We now use \(f\) in time \(S\) on these
components. For \(n=q\ell+r\), the sign at time \(j\) comes from
\(\lambda(q(\ell+j)+r)\).

Write \(\sigma_{\omega,q,r}\) for the spectrum on this component. We
suppress \(q,r\) when the class is fixed. Write \(a=a_\T\), so that
\(a^2\) is the largest atomic mass, and set
\[
 Z_t(B)=\#\{\alpha\in B:s_\omega(\alpha)>t\},\qquad N_t(B)=\E Z_t(B).
\]
Let \(\Gcal\) be the \(\sigma\)-field generated by the multiset of
positive atom masses, including multiplicities. In particular
\(Z_t(\T)\) is \(\Gcal\)-measurable.

\begin{thm}\label{atom}
Fix a joint logarithmic law \(\mu\) and a class \(r\bmod q\).
The distribution of the multiset of positive atom masses depends on
the class only through \(q/\gcd(q,r)\). For each Borel \(B\subseteq\T\)
and \(t>0\),
\begin{equation}\label{count}
 \E[Z_t(B)\mid\Gcal]=m(B)Z_t(\T)\quad\text{a.s.},
 \qquad N_t(B)=m(B)N_t(\T).
\end{equation}
The mean total atomic mass \(\kappa_\mu\) is common to all classes and
moduli of this law, and
\begin{equation}\label{mass}
 \E\sum_{\alpha\in B}s_\omega(\alpha)=\kappa_\mu m(B).
\end{equation}
For a nonempty compact \(D\) put \(E=D\cup(-D)\), \(d=m(E)\).
For each \(u>0\) write \(N=Z_{u^2}(\T)/2\) for the number of reflected
pairs of amplitude greater than \(u\). Almost surely,
\begin{equation}\label{tail}
 d\,\ind_{\{N>0\}}\leq\Prob(a_D>u\mid\Gcal)\leq\min(1,dN).
\end{equation}
Consequently \(\Prob(a_D>u)\geq d\,\Prob(a>u)\) for every \(u\geq0\), and
\begin{equation}\label{component}
 d\,\E a \leq \E a_D\leq \sqrt{\kappa_\mu d/2}.
\end{equation}
Moreover, \(a\leq2/\pi\) almost surely.
\end{thm}

The conditional assertion in \eqref{count} matters. Uniformity of the
unconditional counts at every threshold alone need not give the lower
bound for a hit, as \sect{threechoices} shows. The positions can remain
dependent even after conditioning on the masses.

We first record that the full spectral measures satisfy
\begin{equation}\label{bary}
 \int\sigma_\omega\dpi(\omega)=m .
\end{equation}
For a window \((U,V]\) write \(n=q\ell+r\) on the class. Remove any
term with \(\ell=0\) and replace \(q/(q\ell+r)\) by \(1/\ell\) for
\(\ell\geq1\). This costs \(O_q(1)\) in unnormalised mass. We can
use the endpoints \(y=\max(1,U/q)\), \(x=V/q\) at the same cost,
accounting separately for the first term when \(U/q<1\). Then
\(x/y\leq x\) and \(\log(x/y)=\log(V/U)+O_q(1)\to\infty\).
For \(h>0\) the forms \(q\ell+r\) and \(q\ell+r+qh\) have determinant
\(q^2h\neq0\). Tao's theorem \cite[Theorem~1.2]{Tao16} with
\(\omega(x)=x/y\) makes the \(h\)th coefficient zero. This also covers
initial averages by removing \(n=1\). Conjugation handles negative
indices and the mass is one.

By \eqref{bary} and countability, almost surely no rational point has
positive mass. Since \(f\) is real, the atoms form distinct reflected pairs
of equal mass, and the eigenfunction argument of \sect{inputs} gives
\(a\leq2/\pi\). For the counts, \eqref{bary} immediately gives
\(tN_t\leq m\). To get \eqref{count} we need division.

\subsection{How division changes one coefficient}\label{division}
For \(b\geq1\), on \(\{b\mid J\}\) define
\[
 R_b(x,J)=\big((\lambda(b)x_{bi})_{i\in\Z},J/b\big).
\]
This is the division map of Sawin's model \cite[Definition~1.1]{Sawin20},
in the form used in \cite[\S2.1]{Pouly26}. It intertwines \(T^b\) with \(T\)
and sends \(b\ind_{b\mid J}\mu\) to \(\mu\). Indeed, on writing \(n=b\ell\),
complete multiplicativity gives the signs and \(b/n=1/\ell\) gives the weight.
Changing the rescaled window back costs \(O_b(1)\) before normalisation.
This proves the assertion on every finite cylinder.

For \(p\nmid q\), put \(r'=p^{-1}r\bmod q\). Dividing sends the selected
part of class \(r\) to class \(r'\). More precisely,
\[
 (R_p)_*(p\ind_{p\mid J}\mu_{q,r})=\mu_{q,r'} .
\]
On each component of \(\mu_{q,r}\), the law
\(\eta_\omega^{(p)}=p\ind_{p\mid J}\eta_\omega\) is a probability
measure ergodic for \(S^p\), since \(S\) cycles the \(p\) residues.
Let \(\sigma_\omega^{(p)}\) be the spectral measure of \(f\) there,
with atom masses \(s_\omega^{(p)}\). Since \(R_p S^p=S R_p\), the images
of these component laws are \(S\)-ergodic and average to \(\mu_{q,r'}\).
The sign in \(f\circ R_p=-f\) cancels from the correlations. Uniqueness
of ergodic decomposition therefore gives
\begin{equation}\label{distribution}
 \sigma_\omega^{(p)}\ \stackrel{\rm law}{=}\ \sigma_{\omega,q,r'}
 \qquad\text{under }\Prob .
\end{equation}
This equality compares distributions over components. It identifies the
distribution in the original class when \(p\equiv1\bmod q\).

Let \(\alpha\) be an atom on one component. Choose a unit eigenfunction
\(\phi\) at \(\alpha\), phased so that
\(\int f\overline\phi\dd\eta_\omega=\sqrt{s_\omega(\alpha)}\).
Its restriction has modulus one and frequency \(p\alpha\) for \(S^p\).
By ergodicity the restriction of \(\phi\) spans the entire eigenspace
at \(p\alpha\). Consequently
\[
 b_p=p\int_{\{p\mid J\}} f\overline\phi\dd\eta_\omega,\qquad
 |b_p|=\sqrt{s_\omega^{(p)}(p\alpha)} .
\]
The coefficient includes all collisions at \(p\alpha\) and any cancellation.

The functions \((p\ind_{p\mid J}-1)/\sqrt{p-1}\), \(p\nmid q\),
are orthonormal on \(\eta_\omega\) by uniformity of the residues conditional
on \(C_{q,r}\). Bessel applied to \(f\overline{\phi}\) yields
\begin{equation}\label{sbessel}
 \sum_{p\nmid q}
 \frac{\big|\sqrt{s_\omega^{(p)}(p\alpha)}-\sqrt{s_\omega(\alpha)}\big|^2}{p-1}
 \leq\sum_{p\nmid q}\frac{|b_p-\sqrt{s_\omega(\alpha)}|^2}{p-1}\leq1 .
\end{equation}
Only the masses enter the left side, so eigenfunctions need never be selected
jointly across components.

For a unit \(v\bmod q\) and \(P\) sufficiently large, put
\[
 \Acal_{P,v} z_p=\frac1{W_v}
 \sum_{\substack{p\leq P\\p\equiv v\bmod q}}\frac{z_p}p,\qquad
 W_v=\sum_{\substack{p\leq P\\p\equiv v\bmod q}}\frac1p .
\]
For \(q=1\) use all primes. For fixed \(q,v\) we have \(W_v\to\infty\)
by Dirichlet's theorem in its reciprocal-sum form
(see \cite[(1)]{LZ10} for \(q\geq3\)). As in \eqref{bessel}, the
mean absolute difference of the two square roots in \eqref{sbessel}
is at most \(W_v^{-1/2}\). For every Borel \(B\) the proof of
\eqref{mix} also gives
\begin{equation}\label{mixq}
 B_{P,v}(\alpha):=\Acal_{P,v}\ind_B(p\alpha)\longrightarrow m(B)
 \quad\text{in }L^2(m).
\end{equation}

\subsection{Transport above a strict threshold}\label{strict}
Fix \(t>0\). On each component list the atoms with \(s_\omega(\alpha)>t\).
There are at most \(K=\lfloor1/t\rfloor\) entries. Outside an exceptional
set of primes, their images under \(\alpha\mapsto p\alpha\) are distinct
atoms of \(\sigma_\omega^{(p)}\) still above \(t\).

Indeed, a collision of distinct entries requires their difference to
have order \(p\), accounting for at most \(\binom K2\) primes. For each
entry, \eqref{sbessel} gives
\[
 \sum_{\substack{p\nmid q\\s_\omega^{(p)}(p\alpha)\leq t}}\frac1p
 \leq\frac1{\big(\sqrt{s_\omega(\alpha)}-\sqrt t\big)^2}<\infty .
\]
All mergers with smaller atoms are already included in the restricted
coefficient. The gap here is strictly positive for each listed entry.
No uniform gap over components is needed.

For any finite collection of positive thresholds take the union of
the exceptional sets, denoted by \(F_\omega\). Its reciprocal sum is
finite on each component, hence
\begin{equation}\label{bad}
 \E\Acal_{P,v}\ind_{\{p\in F_\omega\}}\longrightarrow0
\end{equation}
by bounded convergence. The events are measurable by \eqref{kernel}
applied to the lists and to pairs of entries. This argument also allows
atoms with mass exactly equal to a threshold, since the corresponding
list excludes them.

\begin{proof}[Proof of the conditional count identity \eqref{count}]
Sample \(p\equiv1\bmod q\) independently of the component with the
weights of \(\Acal_{P,1}\). Write \(\E_P,\Prob_P\) for the joint
expectation and probability and use a superscript \((p)\) for quantities
defined from \(\sigma_\omega^{(p)}\).

For \(s>0\) write \(C_s=Z_s(\T)\). By \eqref{distribution},
\(C_s^{(p)}\) and \(C_s\) have the same distribution. By the injection
above \(C_s^{(p)}\geq C_s\) except on an event of probability \(o(1)\).
Since \(C_s\leq 1/s\),
\[
 \E_P|C_s^{(p)}-C_s|=2\E_P(C_s-C_s^{(p)})_+=o(1).
\]
The counts are integers. The injection is therefore a bijection with
probability \(1-o(1)\), simultaneously at any fixed finite list of
positive thresholds.

Let \(A\) be an event determined by the counts \(C_s\) at finitely
many positive rational thresholds. Include \(t\) in the list of
thresholds used for the bijections. On the good event
\(\ind_{A^{(p)}}=\ind_A\) and the restricted list above \(t\) consists
exactly of the images \(p\alpha\) of the original entries. For the finite
measure \(\nu_A(B)=\E[\ind_A Z_t(B)]\), \eqref{distribution} gives
\[
 \begin{aligned}
 \nu_A(B)&=\E_P[\ind_{A^{(p)}} Z_t^{(p)}(B)]\\
 &=\E_P\!\left[\ind_A\sum_{s_\omega(\alpha)>t}\ind_B(p\alpha)\right]+o(1)
   =\int_\T B_{P,1}(\alpha)\dd\nu_A(\alpha)+o(1).
 \end{aligned}
\]
The error tends to zero since the counts are bounded by \(1/t\).
As \(t\nu_A\leq m\), \eqref{mixq} gives
\(\nu_A(B)=m(B)\nu_A(\T)\).

The \(j\)th largest mass is the supremum of the positive rationals \(s\)
with \(C_s\geq j\), using zero for an empty supremum. Thus these events
generate \(\Gcal\). The monotone class theorem extends the equality to
all \(A\in\Gcal\), giving the conditional identity. Taking expectations
gives the mean counts.
\end{proof}

\lead{A finite estimate}
For the excess \(V_t(B)=\E\sum_{\alpha\in B}(s_\omega(\alpha)-t)_+\)
one can dispense with the gap entirely. Outside the collision primes
each listed image contributes its restricted excess. Replacing the
restricted mass by the original costs at most twice the amplitude change,
since \(x\mapsto(x^2-t)_+\) is \(2\)-Lipschitz on \([0,1]\).
At a collision prime the whole list costs at most one. Thus
\[
 V_t(B)\geq\int_\T B_{P,1}\dd V_t
               -2K W_1^{-1/2}-\binom K2 W_1^{-1}.
\]

\begin{proof}[Proof of the hit bounds \eqref{tail}]
For \(u>0\) put \(Y=Z_{u^2}(E)/2\). Both \(Y\) and \(N\) count pairs.
By reflection \(\{Y>0\}=\{a_D>u\}\). Equation \eqref{count} gives
\(\E[Y\mid\Gcal]=dN\). Now
\[
 \ind_{\{Y>0\}}\leq Y\leq N\ind_{\{Y>0\}} .
\]
Condition on \(\Gcal\). For \(N>0\), dividing by \(N\) gives the lower
bound. The first inequality bounds the probability by \(dN\), and
every probability is at most one. For \(N=0\) there is no hit.

Taking expectations proves \(\Prob(a_D>u)\geq d\,\Prob(a>u)\).
Letting \(u\downarrow0\) covers zero, and integration gives the lower
bound in \eqref{component}. Taking \(q=1\) and a maximising law for the
circle in \eqref{maxlaw} recovers the logarithmic comparison.
\end{proof}

\subsection{Which features are common to different classes?}\label{classes}
\begin{proof}[Proof of the assertion on multisets]
Fix \(q\), a unit \(v\bmod q\) and two classes \(r\) and \(r'=v^{-1}r\).
Consider thresholds \(t_1,\ldots,t_l>0\) and nonnegative integers
\(k_1,\ldots,k_l\). In class \(r\) take the event
\[
 Z_{t_i}(\T)\geq k_i \quad\text{for every }1\leq i\leq l .
\]
By the simultaneous injection of \sect{strict} this event persists
in the restricted spectrum outside \(F_\omega\). Its probability in
class \(r'\) is therefore at least its probability in class \(r\), by
\eqref{distribution} and \eqref{bad} for primes \(p\equiv v\bmod q\).
Using \(v^{-1}\) gives the reverse inequality.

These joint upper tails determine the distributions of the finite
count vectors by inclusion--exclusion. The recovery of the masses from
rational thresholds in \sect{strict} now gives the same law of the
mass multiset along each orbit of the units modulo \(q\).

If \(b=\gcd(q,r)\), put \(q'=q/b,\ r'=r/b\). Division by \(b\) sends
\(\mu_{q,r}\) to \(\mu_{q',r'}\), since the former is obtained by
conditioning \(b\ind_{b\mid J}\mu\) on \(J/b\equiv r'\bmod q'\).
It intertwines \(T^q\) and \(T^{q'}\) and changes \(f\) only by the
constant sign \(\lambda(b)\). The same ergodic decomposition argument
as in \eqref{distribution} gives equality in law of the two spectra.
All reduced residues modulo \(q'\) are in one orbit, proving the claim.
\end{proof}

\begin{proof}[Proof of the mass formula \eqref{mass}]
By integration of \eqref{count} over \(0<t<1\), the mean atomic
measure in each class is proportional to \(m\). Let \(k(q,r)\) be its
total mass and set \(\kappa_\mu=k(1,0)\). For \([q](\alpha)=q\alpha\),
on each original component one has
\begin{equation}\label{averageclass}
 \frac1q\sum_{r=0}^{q-1}\sigma_{\omega,q,r}
       =[q]_*\sigma_{\omega,1,0}.
\end{equation}
Both \(h\)th Fourier coefficients are
\(\int(f\circ T^{qh})f\dd\mu_\omega\). The map \([q]\) has finite
fibres, so the pushforward preserves total atomic mass. On the left a
finite mixture averages atomic masses. Taking expectations gives
\(q^{-1}\sum_{r=0}^{q-1} k(q,r)=\kappa_\mu\).

Induct on \(q\). If \(\gcd(q,r)>1\), division reduces to a smaller
modulus and gives \(k(q,r)=\kappa_\mu\) by induction. All unit residues
have the same \(k(q,r)\), so the average forces that value to be
\(\kappa_\mu\) as well.
\end{proof}

One can also deduce the constancy of the total from
\cite[(2.3) and the proof of Lemma~3.3]{Pouly26}. Indeed, take the
componentwise Kronecker projection \(H_1\) of \(f\). Applied at order one, (2.3) there
gives \(|H_1|\circ R_b=|H_1|\) on \(b\mid J\). The proof of the lemma
therefore gives independence of each event \(\{|H_1|>s\}\) from every
residue class. The discrete spectral subspace is unchanged on passing to
\(T^q\), since \([q]\) has finite fibres. Restriction to an invariant
class commutes with the projection for \(T^q\). Thus
\(k(q,r)=\E_\mu(|H_1|^2\mid C_{q,r})=\E_\mu|H_1|^2\).
The proof by \eqref{averageclass} uses only the spectra of \(f\).

Since each atom in \(D\) has a distinct partner in \(E\), \eqref{mass} gives
\begin{equation}\label{paired}
 2(\E a_D)^2\leq 2\E a_D^2
       \leq \E\sum_{\alpha\in E}s_\omega(\alpha)=\kappa_\mu d .
\end{equation}
This completes \eqref{component}. For \(d>0\), vanishing of the mean
maximum in one class forces \(\kappa_\mu=0\) by \eqref{mass} applied to
\(D\). It then holds in every class of the same law.

\subsection{How many pairs can affect the bound?}\label{ranks}
Order the amplitudes of the reflected pairs as
\(a_1=a\geq a_2\geq\cdots\), keeping ties and appending zeros if necessary.
Each pair of mass \(2a_j^2\) contributes one entry. Put
\(\beta_j=\Prob(a_j>0)\), the proportion of components with at least
\(j\) pairs.

\begin{cor}\label{remainder}
In the setting of \Thm{atom}, let \(0<d\leq1\) and put
\[
 k=\lfloor 1/d\rfloor,\qquad \rho=1-kd,\qquad
 w_j=\begin{cases}
 d&1\leq j\leq k,\\
 \rho&j=k+1,\\
 0&j>k+1.
 \end{cases}
\]
Then, almost surely,
\begin{equation}\label{ranke}
 d a_1\leq\E[a_D\mid\Gcal]\leq\sum_{j\geq1}w_j a_j .
\end{equation}
In particular the excess after accounting for a largest pair satisfies
\begin{equation}\label{gap}
 \begin{aligned}
 0\leq \E a_D-d\,\E a_1
    &\leq d\sum_{j=2}^{k}\E a_j+\rho\,\E a_{k+1}\\
    &\leq\sqrt{\big[d(1-d)-\rho(d-\rho)\big]\,\beta_2
                     \big(\kappa_\mu/2-\E a_1^2\big)} .
 \end{aligned}
\end{equation}
Keeping the first pair gives
\begin{equation}\label{fullbound}
 \E a_D\leq\sqrt{\big[d-\rho(d-\rho)\big]\,\beta_1\,\kappa_\mu/2}.
\end{equation}
For \(d=0\) we have \(a_D=0\) almost surely.
\end{cor}
\begin{proof}
For each \(u>0\) the count \(N\) in \eqref{tail} equals
\(\#\{j:a_j>u\}\). The weights fill a unit of mass in steps of size \(d\),
with the last step shortened if necessary. Thus
\[
 \min(1,dN)=\sum_{j\geq1} w_j\ind_{\{a_j>u\}} .
\]
For each \(A\in\Gcal\), multiply \eqref{tail} by \(\ind_A\) and take
expectations at this fixed \(u\). Integrate the resulting scalar
inequalities over \(0<u<1\). This gives
\[
 d\,\E[\ind_A a_1]\leq \E[\ind_A a_D]
       \leq\E\!\left[\ind_A\sum_{j\geq1} w_j a_j\right],
\]
which proves \eqref{ranke} without choosing versions of the conditional
probabilities simultaneously in \(u\).

Take expectations in \eqref{ranke} and subtract \(d\,\E a_1\) for the
first inequality on the right of \eqref{gap}. For \(i=1,2\), apply
Cauchy--Schwarz over components and ranks, inserting the indicator
\(\ind_{\{a_j>0\}}\) beside \(w_j\). This gives
\[
 \left(\sum_{j\geq i}w_j\E a_j\right)^2
 \leq\left(\sum_{j\geq i}w_j^2\beta_j\right)
             \E\sum_{j\geq i}a_j^2
 \leq\beta_i\left(\sum_{j\geq i}w_j^2\right)\E\sum_{j\geq i}a_j^2 .
\]
By \eqref{mass}, \(\E\sum_{j\geq1}a_j^2=\kappa_\mu/2\).
The squared weights sum to \(kd^2+\rho^2=d-\rho(d-\rho)\).
Omitting \(w_1^2=d^2\) proves \eqref{gap}, and keeping it gives
\eqref{fullbound}. For \(d=0\) use \eqref{paired}.
\end{proof}

If \(1/2\leq d\leq1\), the only possible weight after \(w_1\) is
\(w_2=1-d\), including at \(d=1/2\). Hence
\[
 0\leq \E a_D-d\,\E a_1
 \leq (1-d)\E a_2
 \leq(1-d)\sqrt{\beta_2\,(\kappa_\mu/2-\E a_1^2)} .
\]
For example, at \(d=2/3\) the coefficient \(1/3\) replaces
\(\sqrt{d(1-d)}=\sqrt2/3\). In general \(\rho(d-\rho)>0\) precisely
when \(1/d\) is not an integer. The factor \(\beta_2\) also discards
components carrying just one pair. If \(\beta_2=0\), the lower comparison is exact.

\section{Counts, probabilities and the comparison factor}\label{examples}
The examples separate uniformity of mass, uniformity of mean counts
and the probability of a hit. For any stationary sign process with a
profinite origin, the arguments of \sect{threshold} apply if division
preserves the law as in \sect{division} and \eqref{bary} holds in
each class. We specify which models have these properties.

Sawin's construction \cite[proof of Theorem~3.1]{Sawin20} in degree one
gives the single square wave of \sect{discrete} up to a change of phase.
His proof of Theorem~3.2 uses a modulation by residues after removing
prime factors of the modulus. We use this idea in \sect{allsharp}.
Prescribing conditional means lets us control the masses and which
atoms occur together. For a related example involving two adjacent
signs and a moving maximum see \cite[Proposition~7.1]{Isolated26}.

\subsection{Signs with prescribed conditional means}\label{means}
Choose a finite vector \(V=(V_1,\ldots,V_k)\) with a density on \(\T^k\)
and independent uniform phases \(U_1,\ldots,U_k\), independent of \(V\).
Given \(U,V\), take independent signs \(X_j\), \(j\in\Z\), with
\[
 \E(X_j\mid U,V)=\sum_{i=1}^k c_i(V)\cos(2\pi(U_i+jV_i)),\qquad
 c_i(V)>0,\quad\sum_i c_i(V)\leq1.
\]
To construct them, write \(z_j\) for the displayed mean and take
\(X_j=1\) when an independent uniform variable on \([0,1]\) is at most
\((1+z_j)/2\), using a fresh variable at each \(j\).
For almost every \(V\), the numbers \(1,V_1,\ldots,V_k\) are rationally
independent. Given such \(V\), the law is an ergodic factor of the product
of a torus rotation and a mixing Bernoulli shift. Hence mixing over \(V\)
gives an ergodic decomposition, allowing repetitions. The same holds for
a finite mixture of choices of \(k\).

For \(h\neq0\), conditional independence and integration over the phases
give
\[
 \E(X_0X_h\mid V)=\E(z_0z_h\mid V)
   =\frac12\sum_i c_i(V)^2\cos(2\pi hV_i).
\]
The cross terms vanish because the phases are independent. At \(h=0\)
we have \(X_0^2=1\), so the remaining term has only a constant Fourier
coefficient. Uniqueness gives
\begin{equation}\label{model}
 \sigma_V=\sum_{i=1}^k\frac{c_i(V)^2}{4}
             (\delta_{V_i}+\delta_{-V_i})
       +\left(1-\frac12\sum_{i=1}^k c_i(V)^2\right)m .
\end{equation}

The weights \(c_i^2/4\) govern the mean atomic mass. Counting at a
threshold keeps just the frequencies for which \(c_i^2/4>t\). To decide
whether a set is hit, we also need to know which frequencies occur together.

\subsection{Three choices of frequencies}\label{threechoices}
\lead{Equality under division}
Take \(k=1\), \(c_1=1\) and \(V_1\) uniform. Then \(\E\sigma_V=m\) and
\[
 a_\T=\tfrac12,\qquad a_D=\tfrac12\ind_E(V_1),\qquad
 \Prob(a_D>u)=d\,\Prob(a_\T>u)\quad(u\geq0).
\]
In particular, \(\E a_D=d\,\E a_\T=d/2\).
Adjoin an independent Haar profinite origin \(J\). Conditional on \(b\mid J\),
the process \((\lambda(b)X_{bj})_j\) and \(J/b\) have the original joint law.
Indeed \(V_1\) becomes \(bV_1\), and \(U_1\) shifts by \(1/2\) if
\(\lambda(b)=-1\). Both variables remain independent and uniform, as does
\(J/b\), and the sampled signs remain conditionally independent.
At fixed irrational \(V_1\), adjoining \(J\) preserves ergodicity since the
rotation and the profinite translation have no common eigenvalue other
than one. Thus \(d\) is sharp for stationary models with these division
identities and mean spectrum \(m\). Its optimality for \(\lambda\) itself
is a separate question.

\lead{Uniform atomic mass with nonuniform counts}
Let \(A=[-1/4,1/4]\bmod 1\). For \(k=1\), take the density \(w\) of \(V_1\)
and the amplitude \(c_1\) to be \((w,c_1)=(2/5,1)\) on \(A\) and
\((8/5,1/2)\) off \(A\). Then \(w c_1^2=2/5\) everywhere. By \eqref{model}
the mean atomic measure is \(m/5\) and the mean spectrum is \(m\).
At threshold \(1/8\) only the pair on \(A\) survives. Hence
\[
 N_{1/8}(A)=N_{1/8}(\T)=2/5,\qquad m(A)N_{1/8}(\T)=1/5 .
\]
Thus \eqref{mass} and \eqref{bary} alone do not imply uniform mean counts.

\lead{Uniform counts with too few components meeting a set}
Let \(A=[-1/3,1/3]\bmod 1\). With probability \(1/2\) take two independent
uniform frequencies in \(A\). Otherwise take one uniform frequency in \(A^c\).
Set every \(c_i=1/2\). Each atom has mass \(1/16\). Below this threshold
the expected counts in \(A,A^c\) are respectively two and one, uniform
within each set. Thus \(N_t=3m\) for \(0<t<1/16\) and \(N_t=0\) for
\(t\geq1/16\). The mean atomic measure is \(3m/16\) and the mean spectrum is \(m\).
The four atoms in \(A\) occur together, so only half the components meet \(A\). In particular,
\[
 \E a_A=\tfrac18<\tfrac16=m(A)\E a_\T.
\]
Even knowing the mean counts at every threshold does not give the lower
comparison for the maximum.

\subsection{Equal total mass but different counts modulo two}\label{evenodd}
Even with all the division identities, the mean counts in \eqref{count}
can vary between classes of the same modulus. Choose independent Haar variables
\(J\in\Zh\) and \(U,V\in\T\). Put
\[
 \chi(z)=(-1)^{v_2(z)},\qquad
 v_2(z)=\sup\{h\in\Z_{\geq0}:2^h\mid z\}.
\]
Define \(\chi\) arbitrarily on the null set of infinite valuation.
Given \(J,U,V\), draw independent signs with means
\[
 \E(X_j\mid J,U,V)=\chi(J+j)\cos(2\pi(U+jV)).
\]
The process with origin \(J\) is stationary. Conditional on \(b\mid J\),
division replaces \((J,V)\) by \((J/b,bV)\) and shifts \(U\) by \(1/2\)
exactly when \(\lambda(b)\chi(b)=-1\). This follows from
\(\chi(bz)=\chi(b)\chi(z)\) almost surely. The joint law is preserved.

At fixed irrational \(V\), translation by \((V,1)\) on \(\T\times\Zh\)
is ergodic by the character criterion. Its product with the independent
Bernoulli shift is ergodic since the latter is mixing. The sign process
with origin is a factor of that product. The conditional mean has
purely discrete spectrum and squared norm \(1/2\). The centred noise
contributes \(m/2\), since it is orthogonal to the mean and uncorrelated
at distinct times.

The function \(\chi\) depends only on the \(2\)-adic coordinate. Its only
nonzero Fourier coefficients on \(\Zh\) are
\[
 \widehat\chi(0)=\tfrac13,\qquad
 \widehat\chi(a/2^j)=(-1)^j\frac4{3\cdot2^j}
 \quad(j\geq1,\ a\text{ odd}).
\]
Indeed, \(v_2=h\) has probability \(2^{-h-1}\), giving the mean.
At conductor two the odd part contributes \(-1/2\) and the even part
\(-\widehat\chi(0)/2\). For larger conductors the odd part vanishes and
\(z=2z'\) multiplies the preceding coefficient by \(-1/2\).

In the full system the two translates of these frequencies by \(\pm V\)
are disjoint. Their amplitudes are half the absolute coefficients, so
the largest is \(1/3\). Division by two gives the same distribution in
the even class. In the odd class \(\chi(J+2h)=1\), leaving only the
pair at \(\pm2V\) with amplitudes \(1/2\). Thus
\[
 \begin{array}{c|ccc}
 r\bmod 2 & a & Z_{1/8}(\T)& \text{total atomic mass}\\ \hline
 0&1/3&0&1/2\\
 1&1/2&2&1/2
 \end{array}
\]
Averaging over \(V\) gives mean spectrum \(m\) in both classes.
Thus the reduced modulus in \Thm{atom} matters even for models
satisfying division.

\subsection{Equality with two largest pairs}\label{sharp}
We modify \sect{evenodd} to attain the bounds for \(1/2\leq d<1\).
For \(z\) of finite valuation let \(w=z/2^{v_2(z)}\). Replace \(\chi(z)\) by
\[
 \psi(z)=
 \begin{cases}
  1 &\text{if } w\equiv\pm1\bmod 8,\\
 -1 &\text{if } w\equiv\pm3\bmod 8.
 \end{cases}
\]
The two signs give a character of the units modulo eight. Thus
\(\psi(bz)=\psi(b)\psi(z)\) almost surely for each \(b\), and the same
division argument applies.

In the odd class, observed at steps of two, the sequence \(\psi(J+2h)\) is a cyclic shift of
\((1,-1,-1,1)\) repeated periodically. Its only frequencies are
\(\pm1/4\), both of amplitude \(1/\sqrt2\), as follows by writing the
period as \(\cos(\pi h/2)-\sin(\pi h/2)\). Multiplication by
\(\cos(2\pi(U+2hV))\) therefore gives, for irrational \(V\), four distinct
atoms at \(\pm2V\pm1/4\), each of amplitude \(c=1/(2\sqrt2)\).
The remaining spectrum is \(m/2\). Averaging over \(V\) again gives \(m\).

Mix this law with independent fair signs and an independent Haar
origin, giving the first law probability \(\beta\in(0,1]\). The mixture
still satisfies division. The two branches have atomic masses \(1/2\)
and zero, respectively, both in the full system and in the odd class.
Thus \(\kappa_\mu=4\beta c^2\) and \(\E a^2=\beta c^2\) in that class.

Take \(D=[-d/2,d/2]\bmod 1\). The points \(2V+1/4\) and \(2V-1/4\)
are antipodal, so on the first branch the probability of a hit is
\(\min(1,2d)\). Thus \(\E a_D=\beta c\min(1,2d)\). For \(1/2\leq d<1\)
this gives
\[
 \E a_D-d\,\E a=(1-d)\E a_2
    =(1-d)\sqrt{\beta\,(\kappa_\mu/2-\E a^2)}=(1-d)\beta c .
\]
For \(0<d<1/2\) the gap is \(d\beta c\), still attaining the bound
in terms of the individual ranks.

\subsection{A small maximum with purely discrete spectrum}\label{discrete}

For a logarithmic law, \eqref{mass} gives mean atomic mass \(\kappa_\mu/4\)
in every band of measure \(1/4\). The size of an individual atom is a
different question.
For example, take independent uniform \(U_i,V_i\in\T\), \(1\leq i\leq k\),
and the stationary signs
\[
 X_j=\prod_{i=1}^k\operatorname{sgn}\cos(2\pi(U_i+jV_i)).
\]
For almost every \(V\), the numbers \(1,V_1,\ldots,V_k\) are rationally
independent, so translation by \(V\) on the \(U\)-torus is ergodic and distinct
characters have distinct frequencies. All the spectral mass is discrete and
equals one. Indeed the coefficient of \(\operatorname{sgn}\cos(2\pi u)\) at
\(h\neq0\) is \(2\int_{-1/4}^{1/4} e(-hu)\dd u=2\sin(\pi h/2)/(\pi h)\),
and the mean is zero. The largest amplitude of the product is \((2/\pi)^k\).
At \(k=1\) this attains the bound of \sect{inputs}. As \(k\to\infty\)
the largest amplitude tends to zero while the atomic mass stays equal
to one.

\section{Equality at every prescribed measure}\label{allsharp}
The two-pair example attains the last bound of \eqref{gap} for
\(d\geq1/2\). For smaller \(d\) we use more pairs. We construct
a compact set whose translates by an arithmetic progression cover as
much of the circle as their number permits. We then realise those
translates as frequencies in one residue class.

\begin{prop}\label{exact}
Fix \(0<d<1\) and \(0<\beta\leq1\). Put \(k=\lfloor1/d\rfloor\)
and \(q=k(k+1)\). There is a stationary sign process with profinite
origin satisfying division and \eqref{bary} in every class, with the
following property. In the class \(1\bmod q\) we have
\(\beta_1=\beta_2=\beta\), and some symmetric compact \(D\) of measure
\(d\) gives equality in the upper bounds of \eqref{ranke},
\eqref{gap} and \eqref{fullbound}.
\end{prop}

\subsection{Two patterns of equally spaced points}
Use \(q=k(k+1)\) and the weights \(w_j\) of Corollary~\ref{remainder}.
Choose \(0<\tau\leq1\) so that
\[
 d=\frac{\tau}{k}+\frac{1-\tau}{k+1}.
\]
Write points of \(\T\) as \((i+x)/q\) with \(i\bmod q\) and
\(-1/2\leq x\leq1/2\). Let \(D\) be the union of the two closed sets
specified by
\[
 \begin{array}{lll}
  k\mid i      &\text{and}& |x|\leq\tau/2,\\
  k+1\mid i    &\text{and}& \tau/2\leq |x|\leq1/2 .
 \end{array}
\]
We include a boundary point if either representation qualifies. The
resulting finite union of closed arcs and possibly points is symmetric
and has measure \(d\).

For uniform \(\theta=(i+x)/q\), the residue \(i\) is uniform and
independent of \(x\), ignoring the finitely many endpoints. At fixed
\(x\), adding \(1/q\) advances \(i\) by one. For each integer \(n\geq1\)
the probability that at least one of the first \(n\) points
\(\theta,\theta+1/q,\ldots,\theta+(n-1)/q\) belongs to \(D\) is
\begin{equation}\label{cover}
 \tau\min(1,n/k)+(1-\tau)\min(1,n/(k+1))=\min(1,nd).
\end{equation}
Indeed, for \(n\leq k\) no two points hit in either pattern, and for
\(n\geq k+1\) both patterns guarantee a hit.

\subsection{Realising the frequencies in one class}
For \(z\in\Zh\) remove all factors at primes dividing \(q\) and reduce
the result modulo \(q^2\). More precisely, put
\[
 G=(\Z/q^2\Z)^\times,\qquad
 z^\ast=\frac{z}{\prod_{p\mid q}p^{v_p(z)}}\bmod q^2\in G .
\]
This is defined off a Haar null set. For each positive integer \(b\),
\((bz)^\ast=b^\ast z^\ast\) there. The kernel of reduction from \(G\)
to the units modulo \(q\) consists of the \(1+qs\), \(s\bmod q\),
with multiplication corresponding to addition of \(s\). Choose a
representative \(g\) of each coset of this kernel. Define
\[
 F(s)=\sum_{j=0}^{k}w_{j+1}e(js/q),\qquad
 R\big(g(1+qs)\big)=F(s).
\]
The representation is unique and \(|F|\leq\sum_jw_j=1\).

Take independent Haar variables \(U,V\in\T,\ J\in\Zh\) and an
independent uniform \(A\in G\). As in \sect{means}, draw independent
signs conditionally on these variables with means
\begin{equation}\label{prescribed}
 z_h=\operatorname{Re}\!\left(e(U+hV)\,R\big(A(J+h)^\ast\big)\right)
       \qquad(h\in\Z).
\end{equation}
Shifting advances \(U,J\) by \(V,1\), respectively. Conditional on
\(b\mid J\), replacing the signs by \((\lambda(b)X_{bh})_h\) and the
origin by \(J/b\) amounts to the substitution
\[
 (U,V,J,A)\longmapsto
 \left(U+\frac{1-\lambda(b)}4,\ bV,\ J/b,\ Ab^\ast\right).
\]
The new parameters have the original product law, and the sampled
signs remain conditionally independent. This proves division. In every
class the correlation at a nonzero lag vanishes after averaging over
\(U,V\), since the modulating factors involve only \(J,A\). Thus
\eqref{bary} holds.

At fixed \(A\) and irrational \(V\), the system is ergodic by the
rotation and independent noise argument in \sect{evenodd}. Now condition
on \(J\equiv1\bmod q\) and observe time \(q\). In this class
\[
 (J+qh)^\ast\equiv J+qh\equiv J(1+qh)\pmod{q^2}.
\]
Writing \(AJ=g(1+qs)\) in \(G\), we have
\(A(J+qh)^\ast=g(1+q(s+h))\). Thus every unit \(A\) gives the same
advance \(s\mapsto s+h\). The conditional mean at step \(h\) is
\[
 z_{qh}=\operatorname{Re}\!\left(e(U+qhV)F(s+h)\right).
\]
The rotation on this class is ergodic in time \(q\), as in
\sect{threshold}. Each \(e(U+js/q)\) is a unit eigenfunction at \(qV+j/q\)
for the restricted rotation. Taking the real part splits the coefficient
\(w_{j+1}\) into two equal amplitudes. The frequencies and their negatives
are distinct since \(V\) is irrational and \(k<q\). The centred noise
contributes only a multiple of \(m\), as in \sect{evenodd}. Thus with
\(S_d=\sum_j w_j^2=kd^2+\rho^2\), the component spectrum of the signs is
\[
 \sum_{j=0}^{k}\frac{w_{j+1}^2}{4}
  \left(\delta_{qV+j/q}+\delta_{-qV-j/q}\right)
   +\left(1-\frac{S_d}{2}\right)m .
\]
This computation uses correlations on the rotation with independent
noise. They are the same on its sign factor, so no recovery of the
hidden parameters from the signs is needed.

\begin{proof}[Conclusion of the proof of Proposition~\ref{exact}]
With probability \(\beta\) use \eqref{prescribed}, and otherwise take
independent fair signs with an independent Haar origin. Both branches
satisfy division and \eqref{bary}. In the selected class the first branch
has \(a_j=w_j/2\) and the second has no atoms. At least two weights are
positive for \(d<1\), so \(\beta_1=\beta_2=\beta\).

The mass list distinguishes the branches. On the first branch this list
is constant, hence \(\theta=qV\) remains uniform given the masses.
At any positive amplitude threshold the qualifying indices are exactly
\(0,\ldots,N-1\), with the empty list allowed. Ties cause no ambiguity
since the threshold is strict. The set \(D\) is symmetric. Therefore
\eqref{cover} gives conditional hit probability \(\min(1,dN)\), attaining
the right side of \eqref{tail}. On the second branch both sides are zero.

Integrating gives equality on the right of \eqref{ranke}. In the selected
class, direct substitution yields
\[
 \E a_D=\frac{\beta S_d}{2},\qquad
 \kappa_\mu=\frac{\beta S_d}{2},\qquad
 \E a_1^2=\frac{\beta d^2}{4},\qquad
 \E a_D-d\,\E a_1=\frac{\beta(S_d-d^2)}2 .
\]
The right sides of \eqref{gap} and \eqref{fullbound} are therefore exactly
the excess and the full mean, respectively.
\end{proof}

\lead{Example at \(d=2/5\)}
Take \(\beta=1\). Here \(k=2\), \(\rho=1/5\), \(\tau=2/5\) and \(q=6\).
The three amplitudes are \(1/5,1/5,1/10\). Write \(H_n\) for a hit
among the first \(n\) points of \eqref{cover}. The two patterns have
the following conditional probabilities.
\[
 \begin{array}{c|c|ccc}
 \text{Accepted residues }i\bmod 6&\text{Weight}&
  \Prob(H_1)&\Prob(H_2)&\Prob(H_3)\\ \hline
 \{0,2,4\}&2/5&1/2&1&1\\
 \{0,3\}  &3/5&1/3&2/3&1\\ \hline
 \text{Average}&1&2/5&4/5&1
 \end{array}
\]
With probability \(4/5\) one of the first two pairs meets \(D\). On the
remaining fifth the third pair gives the maximum. Hence
\[
 \E a_D=\frac45\cdot\frac15+\frac15\cdot\frac1{10}
     =\frac9{50},\qquad
 \E a_D-d\,\E a_1=\frac9{50}-\frac2{25}=\frac1{10}.
\]

Here the model, class and compact set may depend on \(d\). These
examples establish sharpness for the stated stationary models. For
the Liouville function it remains open whether any of the component
atoms detected by the test occur with positive probability.

\lead{AI assistance}
OpenAI language models, including ChatGPT and Codex, assisted with the
mathematical arguments, examples, comparison with earlier work and
preparation of the manuscript. Codex also checked finite instances of
the changes of scale, the residue-class identities, the rank bounds and
the examples.

\clearpage
\begingroup
\small\raggedright
\let\oldbibliography\thebibliography
\renewcommand{\thebibliography}[1]{%
 \oldbibliography{#1}\setlength{\itemsep}{2.2pt}\setlength{\parskip}{0pt}}
\renewcommand{\refname}{References}
\phantomsection
\pdfbookmark[1]{References}{references}

\endgroup

\begin{thebibliography}{10}

\bibitem{ADKL26}
J.~Aaronson, A.~I. Danilenko, J.~Ku{\l}aga-Przymus, and M.~Lema{\'n}czyk.
\newblock Unveiling universality, encloseness, and orthogonality in dynamics,
  2026.
\newblock With an appendix by T.~Austin. \arx{2604.21392v1}.

\bibitem{Bourgain90}
J.~Bourgain.
\newblock Double recurrence and almost sure convergence.
\newblock {\em J. Reine Angew. Math.}, 404:140--161, 1990.
\newblock \doi{10.1515/crll.1990.404.140}.

\bibitem{Champagne24}
J.~Champagne, T.~H. L{\^e}, Y.-R. Liu, and T.~D. Wooley.
\newblock Well-distribution modulo one and the primes.
\newblock {\em Proc. Amer. Math. Soc.}, 153(12):5069--5074, 2025.
\newblock \doi{10.1090/proc/17364}. \arx{2406.19491v1}.

\bibitem{EZK13}
T.~Eisner and P.~Zorin-Kranich.
\newblock Uniformity in the {Wiener--Wintner} theorem for nilsequences.
\newblock {\em Discrete Contin. Dyn. Syst.}, 33:3497--3516, 2013.
\newblock \doi{10.3934/dcds.2013.33.3497}. \arx{1208.3977v3}.

\bibitem{Elliott79}
P.~D. T.~A. Elliott.
\newblock {\em Probabilistic Number Theory {I}. {Mean-Value} Theorems}, volume
  239 of {\em Grundlehren der mathematischen Wissenschaften}.
\newblock Springer, New York, 1979.
\newblock \doi{10.1007/978-1-4612-9989-9}.

\bibitem{FH18}
N.~Frantzikinakis and B.~Host.
\newblock The logarithmic {Sarnak} conjecture for ergodic weights.
\newblock {\em Ann. of Math. (2)}, 187:869--931, 2018.
\newblock \doi{10.4007/annals.2018.187.3.6}. \arx{1708.00677v4}.

\bibitem{HXY24}
W.~Huang, L.~Xu, and X.~Ye.
\newblock Polynomial mean complexity and logarithmic {Sarnak} conjecture.
\newblock {\em Ergodic Theory Dynam. Systems}, 44:769--798, 2024.
\newblock \doi{10.1017/etds.2023.22}. \arx{2009.02090v1}.

\bibitem{KLRT24}
A.~Kanigowski, M.~Lema{\'n}czyk, F.~K. Richter, and J.~Ter{\"a}v{\"a}inen.
\newblock On the local {Fourier} uniformity problem for small sets.
\newblock {\em Int. Math. Res. Not. IMRN}, 2024(15):11488--11512, 2024.
\newblock \doi{10.1093/imrn/rnae134}. \arx{2310.05528v3}.

\bibitem{LZ10}
A.~Languasco and A.~Zaccagnini.
\newblock Computing the {Mertens} and {Meissel--Mertens} constants for sums
  over arithmetic progressions.
\newblock {\em Exp. Math.}, 19:279--284, 2010.
\newblock \doi{10.1080/10586458.2010.10390624}. \arx{0906.2132v1}.

\bibitem{MRT15}
K.~Matom{\"a}ki, M.~Radziwi{\l}{\l}, and T.~Tao.
\newblock An averaged form of {Chowla}'s conjecture.
\newblock {\em Algebra Number Theory}, 9:2167--2196, 2015.
\newblock \doi{10.2140/ant.2015.9.2167}. \arx{1503.05121v3}.

\bibitem{MRT20}
K.~Matom{\"a}ki, M.~Radziwi{\l}{\l}, and T.~Tao.
\newblock {Fourier} uniformity of bounded multiplicative functions in short
  intervals on average.
\newblock {\em Invent. Math.}, 220:1--58, 2020.
\newblock \doi{10.1007/s00222-019-00926-w}. \arx{1812.01224v1}.

\bibitem{McN21}
R.~McNamara.
\newblock {Sarnak}'s conjecture for sequences of almost quadratic word growth.
\newblock {\em Ergodic Theory Dynam. Systems}, 41:3060--3115, 2021.
\newblock \doi{10.1017/etds.2020.94}. \arx{1901.06460v3}.

\bibitem{OpenAI26}
{OpenAI}.
\newblock Ordinary two-point correlations of multiplicative functions, 2026.
\newblock Preprint, 24 September.
  \href{https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/preprints/Ordinary-two-point-correlations-of-multiplicative-functions-September-24-2026/final.pdf}{PDF
  at revision \texttt{adc7f1241b42}}.

\bibitem{Pilatte26}
C.~Pilatte.
\newblock Improved bounds for the {Fourier} uniformity conjecture, 2026.
\newblock \arx{2604.26564v1}.

\bibitem{Pouly26}
B.~Pouly.
\newblock {Bernoulli} components and single-pair tests in logarithmic
  {Liouville} systems, 2026.
\newblock \doi{10.5281/zenodo.24578887}.
  \href{https://hexagonmath.org/2611.01198v1}{Hexagon 2611.01198v1}.

\bibitem{Quartic26}
B.~Pouly.
\newblock An explicit bound below one half for a quartic {Liouville}
  correlation, 2026.
\newblock \doi{10.5281/zenodo.24443184}.
  \href{https://hexagonmath.org/2611.00891v1}{Hexagon 2611.00891v1}.

\bibitem{Isolated26}
B.~Pouly.
\newblock An isolated quartic correlation under signed prime dilations, 2026.
\newblock \doi{10.5281/zenodo.24578889}.
  \href{https://hexagonmath.org/2611.01199v1}{Hexagon 2611.01199v1}.

\bibitem{Sawin20}
W.~Sawin.
\newblock Dynamical models for {Liouville} and obstructions to further progress
  on sign patterns.
\newblock {\em J. Number Theory}, 213:1--15, 2020.
\newblock \doi{10.1016/j.jnt.2020.01.012}. \arx{1809.03280v1}.

\bibitem{Tao16}
T.~Tao.
\newblock The logarithmically averaged {Chowla} and {Elliott} conjectures for
  two-point correlations.
\newblock {\em Forum Math. Pi}, 4:e8, 2016.
\newblock \doi{10.1017/fmp.2016.6}. \arx{1509.05422v4}.

\bibitem{Tao17}
T.~Tao.
\newblock Equivalence of the logarithmically averaged {Chowla} and {Sarnak}
  conjectures.
\newblock In C.~Elsholtz and P.~Grabner, editors, {\em Number Theory --
  {Diophantine} Problems, Uniform Distribution and Applications}, pages
  391--421. Springer, 2017.
\newblock \doi{10.1007/978-3-319-55357-3_21}. \arx{1605.04628v1}.

\bibitem{Vaughan77}
R.~C. Vaughan.
\newblock On the distribution of {$\alpha p$} modulo 1.
\newblock {\em Mathematika}, 24:135--141, 1977.
\newblock \doi{10.1112/S0025579300009025}.

\end{thebibliography}
\end{document}